\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A robust Forster theorem with the sign-rank and margin complexity bounds as exact end points},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\sr}{\operatorname{sr}}
\newcommand{\mc}{\operatorname{mc}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\gtwo}{\gamma_2}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\tn}[1]{\|#1\|_*}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\one}{\mathbf{1}}

\title{A robust Forster theorem with the sign-rank and margin complexity bounds as exact end points}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $S$ be a $p\times q$ sign matrix and $D=\sqrt{pq}/\|S\|$ ($\|S\|$ the spectral norm). Forster proved that the sign rank and the margin complexity of $S$ are both at least $D$. We prove one inequality that contains both. If real matrices $A,B$ satisfy $\operatorname{rank}A\le d$ and $S_{xy}(A_{xy}+B_{xy})\ge1$ for all $x,y$, then $\gamma_2(B)\ge D\cdot F(d^2/D^2)$, where $F$ is non-increasing, $F(0)=1$, $F(\rho)>0$ exactly for $\rho<1$, and $F(\rho)=1-O(\rho^{1/3})$. At $d=0$ this is Forster's margin complexity bound and at $B=0$ his sign-rank bound. So $d=o(D)$ coordinates of unbounded size cannot bring $\gamma_2(B)$ below $(1-o(1))D$. A second argument gives $\gamma_2(B)\ge D-2d$, a loss linear in $d$. Both arguments bound the trace norm of $PX$, where $S_{xy}X_{xy}\ge1$ for all $x,y$ and $P$ is an orthogonal projection with an $r$-dimensional kernel, after reweighting at most $r/\varepsilon$ rows ($\varepsilon>0$ a parameter) so that every kernel vector is spread out. Consequences include a dual certificate and a rigidity bound.
\end{abstract}

\section{Introduction}

Throughout, $p,q\ge1$ are integers, all matrices are real, rows are indexed by $x\in[p]$ and columns by $y\in[q]$. For matrices $X,Y$ of the same shape, $X\circ Y$ is the entrywise product and $\ip XY=\sum_{x,y}X_{xy}Y_{xy}$; an inequality between two matrices, or between a matrix and a number, is meant entrywise. We write $\norm X$ for the spectral norm, $\tn X$ for the trace norm (the sum of the singular values), $\norm X_F$ for the Frobenius norm, and $J$ for the all-ones matrix. A \emph{sign matrix} is a matrix $S\in\{-1,1\}^{p\times q}$.

Two classical quantities measure how hard a sign matrix $S$ is to represent by a real matrix. The \emph{sign rank} is
\[
\sr(S)=\min\{\rank A:\ S\circ A>0\}.
\]
For a $p\times q$ matrix $B$ let
\[
\gtwo(B)=\min\Bigl\{\max_{x}\norm{u_x}_2\cdot\max_{y}\norm{v_y}_2:\ B_{xy}=\ip{u_x}{v_y}\text{ for all }x,y\Bigr\},
\]
the minimum over all $k\ge1$ and all vectors $u_x,v_y\in\R^k$. The \emph{margin complexity} is
\[
\mc(S)=\min\{\gtwo(B):\ S\circ B\ge1\};
\]
by \cite[Lemma~3.1]{LMSS07} it is the reciprocal of the largest margin $\min_{x,y}S_{xy}\ip{u_x}{v_y}$ of a realization of $S$ by unit vectors. Lower bounds on these two quantities give lower bounds for unbounded-error communication complexity and for learning with large-margin classifiers \cite{For02,LMSS07}. Forster \cite{For02} proved that every $p\times q$ sign matrix has
\begin{equation}\label{eq:forster}
\sr(S)\ \ge\ \frac{\sqrt{pq}}{\norm S}
\end{equation}
(\cite[Theorem~2.2]{For02}; it is stated as Lemma~4.3 in \cite{LMSS07}). The same quantity bounds the margin complexity,
\begin{equation}\label{eq:mc}
\mc(S)\ \ge\ \frac{\sqrt{pq}}{\norm S},
\end{equation}
which Forster proved in the form that every realization of $S$ by unit vectors has margin at most $\norm S/\sqrt{pq}$ \cite[Theorem~3.1]{For02}; \cite[p.~449]{LMSS07} derives it from Corollary~3.3 and Lemma~3.5 there. For a Hadamard matrix of order $n$ (an $n\times n$ sign matrix $S$ with $SS^{\top}=nI$; Section~\ref{sec:apps}) both bounds equal $\sqrt n$.

Rank counts coordinates and puts no limit on their size; $\gtwo$ limits the length of the vectors and does not count coordinates. This note treats representations that use both at once: $S\circ(A+B)\ge1$, where $A$ has rank at most $d$ and $\gtwo(B)$ is small. Such a representation describes, for example, a large-margin classifier that is given $d$ additional features of unbounded norm (Corollary~\ref{cor:learn}). If $d\ge\sr(S)$ one can take $B=0$. The main theorem says that as long as $d$ is well below the bound~\eqref{eq:forster}, the lower bound~\eqref{eq:mc} survives almost unchanged as a lower bound on $\gtwo(B)$.

\begin{definition}\label{def:F}
For real $\rho\ge0$ put
\[
F(\rho)=\sup_{0<a<1}\,(1-a)\bigl(1-\sqrt{\rho/a}\,\bigr)_+,\qquad t_+=\max(t,0).
\]
In the proof, $a$ is an upper bound on the fraction of rows that is given up (proof of Theorem~\ref{thm:proj}).
\end{definition}

By Lemma~\ref{lem:F}, $F$ is non-increasing, $F(0)=1$, $F(\rho)>0$ exactly when $\rho<1$, and $F(\rho)\ge1-3\cdot2^{-2/3}\rho^{1/3}\ge1-1.89\,\rho^{1/3}$ for every $\rho\ge0$.

\begin{theorem}\label{thm:main}
Let $S\in\{-1,1\}^{p\times q}$, let $\sigma$ be a real number with $\sigma\ge\norm S$, and let $d\ge0$ be an integer. For every $p\times q$ matrix $A$ of rank at most $d$ and every $p\times q$ matrix $B$ with $S\circ(A+B)\ge1$,
\[
\gtwo(B)\ \ge\ \frac{\tn B}{\sqrt{pq}}\ \ge\ \frac{\sqrt{pq}}{\sigma}\cdot F\Bigl(\frac{d^2\sigma^2}{pq}\Bigr).
\]
\end{theorem}

A threshold is covered by the theorem at the cost of one unit of rank: if $S\circ(A+B-\theta J)\ge1$ for a real $\theta$, then $A-\theta J$ has rank at most $d+1$.

\begin{corollary}[end points]\label{cor:ends}
Let $S$ be a $p\times q$ sign matrix, $D=\sqrt{pq}/\norm S$, and for an integer $d\ge0$ let
\[
\mc_d(S)=\inf\{\gtwo(B):\ \rank A\le d,\ S\circ(A+B)\ge1\}.
\]
\begin{enumerate}[(i),nosep]
\item $\mc_0(S)=\mc(S)$, and $\mc_d(S)=0$ if and only if $d\ge\sr(S)$.
\item For every integer $d\ge0$,
\[
\mc_d(S)\ \ge\ D\cdot F(d^2/D^2)\ \ge\ D\Bigl(1-3\cdot2^{-2/3}\,(d/D)^{2/3}\Bigr).
\]
\item At $d=0$, {\rm(ii)} is the bound~\eqref{eq:mc}. For every integer $d<D$, {\rm(ii)} gives $\mc_d(S)>0$, hence $d<\sr(S)$ by {\rm(i)}; this is Forster's bound~\eqref{eq:forster}.
\end{enumerate}
\end{corollary}

\paragraph{Scope.} Theorem~\ref{thm:main} holds for every $p,q\ge1$, every sign matrix $S$, every $\sigma\ge\norm S$ and every integer $d\ge0$. It is a lower bound on $\gtwo(B)$, and its right side is positive exactly when $d\sigma<\sqrt{pq}$, and is $0$ for $d\ge\sqrt{pq}/\sigma$. It gives no lower bound on sign rank beyond Forster's bound~\eqref{eq:forster}. The hypothesis $S\circ(A+B)\ge1$ is required at every entry: the theorem does not apply when some entries of $A+B$ may have the wrong sign by an unbounded amount (Section~\ref{sec:rigid} treats errors of bounded size). The factor $F$ is what the proof gives, with $1-F(\rho)\le1.89\,\rho^{1/3}$; Remark~\ref{rem:sharp} discusses its sharpness.

\paragraph{A loss linear in $d$.} Section~\ref{sec:lin} proves a second bound, $\gtwo(B)\ge\sqrt{pq}/\sigma-2d$ under the hypotheses of Theorem~\ref{thm:main} (Corollary~\ref{cor:lin}). Its loss $2d$ is smaller than the loss $3\cdot2^{-2/3}d^{2/3}(\sqrt{pq}/\sigma)^{1/3}$ of the lower bound that Theorem~\ref{thm:main} gives with Lemma~\ref{lem:F}(iii) exactly when $0<d<\frac{27}{32}\sqrt{pq}/\sigma$ (at $d=0$ both losses are $0$). Near the end point the first bound is the better one: the right side of Theorem~\ref{thm:main} is positive for every $d<\sqrt{pq}/\sigma$, while $\sqrt{pq}/\sigma-2d\le0$ for $d\ge\sqrt{pq}/(2\sigma)$. Both hold, so the larger of the two may be used.

\medskip
Theorem~\ref{thm:main} is a special case of a statement about projections, in which the column space of $A$ is replaced by an arbitrary subspace.

\begin{theorem}[projection form]\label{thm:proj}
Let $S\in\{-1,1\}^{p\times q}$ and $\sigma\ge\norm S$. Let $U\subseteq\R^p$ be a linear subspace of dimension $r\ge0$ and let $P$ be the orthogonal projection of $\R^p$ onto $U^\perp$. Then every $p\times q$ matrix $A$ with $S\circ A\ge1$ satisfies
\[
\tn{PA}\ \ge\ \frac{pq}{\sigma}\cdot F\Bigl(\frac{r^2\sigma^2}{pq}\Bigr).
\]
\end{theorem}

\paragraph{Idea of the proof.} For $r=0$ the statement is trace-norm duality: $\sigma\tn A\ge\ip SA=\sum_{x,y}|A_{xy}|\ge pq$. For $r\ge1$ the projection can destroy this, because a column $a$ of $A$ may lie almost entirely in $U$. Write $a=b+e$ with $b\in U$ and $e\perp U$. If every vector of $U$ were flat, $\norm b_\infty\le\sqrt\varepsilon\,\norm b_2$, then $\norm b_2^2=\ip ab\le\norm a_1\norm b_\infty$ would give $\norm b_2\le\sqrt\varepsilon\,\norm a_1$, so $b$ could carry only a small part of $\ip sa=\norm a_1$ whenever the projection of the column $s$ of $S$ onto $U$ is short. Few columns of $S$ have a long projection, because the projections of all columns of $S$ onto $U$ have total squared length $\norm{QS}_F^2\le r\norm S^2\le r\sigma^2$, with $Q$ the orthogonal projection onto $U$ (each of the $r$ vectors $g$ of an orthonormal basis of $U$ contributes $\norm{S^\top g}_2^2\le\norm S^2$); so at most $\varepsilon r\sigma^2$ columns $s$ have a projection that is too long, $\sqrt\varepsilon\,\norm{Qs}_2\ge1$, and these are discarded in the proof.

A general subspace is not flat. Lemma~\ref{lem:flat} shows that it becomes flat after the rows are multiplied by weights in $[0,1]$, all but $r/\varepsilon$ of which equal $1$ (row $x$ is multiplied by $\sqrt{w_x}$); the weights $w_x$ are limits, along a subsequence, of the numbers $e^{\xi_x}$, where $\xi$ minimizes over $\xi\le0$ a log-determinant with a ridge term minus a linear term. Multiplying rows by weights in $[0,1]$ does not increase the trace norm, and the price is the at most $r/\varepsilon$ reweighted rows.

Forster's proof also rescales rows, in a different way. Call $\max\{u(x)^2/\norm u_2^2:\ 0\ne u\in U\}$ the leverage of row $x$ in $U$. Forster applies the linear map of \cite[Theorem~4.1]{For02} (also stated as \cite[Theorem~B.1]{RS10}) to the row vectors of a rank-$r$ representation of $S$ and its inverse transpose to the column vectors, and then normalizes all vectors; the effect is that every row and every column of the representing matrix is multiplied by a positive number, so that every row has the same leverage $r/p$ in the column space of the new matrix. That theorem assumes the row vectors in general position (any $r$ of them linearly independent), which Forster first arranges by small changes of the row vectors that keep every sign (proof of \cite[Theorem~2.2]{For02}). Lemma~\ref{lem:flat} uses weights at most $1$, changes at most $r/\varepsilon$ rows, makes every weighted leverage at most $\varepsilon$, and applies to every subspace.

\paragraph{Proof map.} Lemma~\ref{lem:flat} (flattening) is used in Theorem~\ref{thm:weighted} (weighted form); Theorem~\ref{thm:weighted} with $M=J$ gives Theorem~\ref{thm:proj}; Theorem~\ref{thm:proj} and Lemma~\ref{lem:tr} give Theorem~\ref{thm:main} and Corollary~\ref{cor:ends}; Theorem~\ref{thm:proj} and a separation argument give the dual certificate, Theorem~\ref{thm:dual}; Theorem~\ref{thm:main} gives Corollary~\ref{cor:had}(a), Corollary~\ref{cor:learn} and Theorem~\ref{thm:rigid}; Theorem~\ref{thm:dual} gives Corollary~\ref{cor:had}(b); Lemma~\ref{lem:flat}, the construction in the proof of Theorem~\ref{thm:weighted} and the first part of the proof of Theorem~\ref{thm:dual} give Theorem~\ref{thm:lin}, which gives Corollaries~\ref{cor:lin} and~\ref{cor:linhad}.

\paragraph{Credit and priority.} Both bounds \eqref{eq:forster} and \eqref{eq:mc} are Forster's \cite[Theorems~2.2 and~3.1]{For02}. Linial, Mendelson, Schechtman and Shraibman improve both to $pq/\gtwo^*(S)$, where $\gtwo^*$ is the dual norm of $\gtwo$ and $\gtwo^*(S)\le\sqrt{pq}\,\norm S$ \cite[Corollary~3.3, Lemma~3.5 and Lemma~4.4]{LMSS07}. The bound of Theorem~\ref{thm:main} depends on $S$ only through the number $\sigma\ge\norm S$, and we do not know whether Theorem~\ref{thm:main} holds with $pq/\gtwo^*(S)$ in place of $\sqrt{pq}/\sigma$. Lemma~\ref{lem:tr} is \cite[Lemma~3.4]{LMSS07}. The case $r=0$ of Theorem~\ref{thm:proj}, $\tn A\ge pq/\norm S$ whenever $S\circ A\ge1$, is Srebro and Shraibman's \cite[Lemma~2]{SS05}. The minimization in Lemma~\ref{lem:flat} is Barthe's convex program for radial isotropic position, the minimization of $\log\det\bigl(\sum_xe^{t_x}v_xv_x^{\top}\bigr)-\sum_xc_xt_x$ (as presented in \cite[Sect.~1]{AKS20}), with every $c_x=\varepsilon$, a ridge term $\delta I_r$ and the constraint $t\le0$; the constraint is what keeps all but $r/\varepsilon$ weights equal to $1$. Lemma~\ref{lem:flat} itself is the coherence-reducing reweighting lemma of Cohen, Lee, Musco, Musco, Peng and Sidford \cite[Lemma~1, a case of Theorem~2]{CLMMPS15}: for a $p\times r$ matrix $V$ whose orthonormal columns span $U$, it gives a diagonal matrix $W$ with entries in $[0,1]$, at most $r/\varepsilon$ of them different from $1$, such that every leverage score of $WV$ is at most $\varepsilon$, and this is~\eqref{eq:flat} with $w_x=W_{xx}^2$. Their proof reweights rows one at a time; the proof by a convex program in Section~\ref{sec:flat} keeps this note self-contained. Earlier extensions of Forster's theorem bound the sign rank of matrices whose entries are bounded away from zero (Forster et al.\ \cite[Theorem~5]{FKLMSS01}), the rank of matrices obtained from a sign matrix by changing $h$ entries to arbitrary nonzero values and the other entries without changing their signs (Forster and Simon \cite[Lemma~9]{FS06}), and the sign rank under both changes combined (Razborov and Sherstov \cite[Theorem~5.1]{RS10}); Forster, Schmitt, Simon and Suttorp \cite[Theorem~3.1]{FSSS03} extend the margin bound~\eqref{eq:mc} to embeddings of real matrices with the sign pattern of $S$. Each of these bounds the rank alone or the margin alone; none has a low-rank part next to a $\gtwo$ part. Remark~\ref{rem:needed} uses a theorem of Bindua, Hatami, Karimi and Robere \cite{BHKR26}. To our knowledge, Theorems~\ref{thm:main}, \ref{thm:proj} and~\ref{thm:lin} have not been stated before.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Notation.} Column $y$ of $S$ is $s_y$; columns of other matrices are named where they are used. For a vector $a\in\R^p$, $\norm a_1$, $\norm a_2$ and $\norm a_\infty$ are the usual norms and $a(x)$ is its coordinate $x$. The all-ones vector in $\R^p$ is $\one$. For a set $G\subseteq[q]$ of columns, $X_G$ is the submatrix of $X$ formed by the columns in $G$.

\paragraph{Trace norm.} We use the duality $\tn X=\max\{\ip XZ:\norm Z\le1\}$ between the trace norm and the spectral norm (see \cite[p.~448]{LMSS07}) in the following three forms.
\begin{enumerate}[(T1),nosep]
\item $|\ip XZ|\le\norm Z\cdot\tn X$.
\item $\tn{LX}\le\norm L\cdot\tn X$ for every matrix $L$ with $p$ columns. Indeed, for $\norm Z\le1$, $\ip{LX}{Z}=\ip{X}{L^{\top}Z}\le\tn X\norm{L^{\top}Z}\le\norm L\tn X$.
\item $\norm{X_G}\le\norm X$ and $\tn{X_G}\le\tn X$ for every $G\subseteq[q]$. Indeed $X_G=XI_G$, where $I_G$ is the $q\times|G|$ matrix whose columns are the standard basis vectors $e_y$, $y\in G$; $\norm{I_G}\le1$, and (T2) applied to transposes gives the second inequality.
\end{enumerate}

\begin{lemma}[{\cite[Lemma~3.4]{LMSS07}}]\label{lem:tr}
For every $p\times q$ matrix $B$, $\tn B\le\sqrt{pq}\cdot\gtwo(B)$.
\end{lemma}

We also use that $\gtwo(cB)=|c|\gtwo(B)$ for real $c$, and that $|B_{xy}|\le\gtwo(B)$ for all $x,y$ (by the Cauchy--Schwarz inequality in the definition).

\begin{lemma}\label{lem:F}
The function $F$ of Definition~\ref{def:F} has the following properties.
\begin{enumerate}[(i),nosep]
\item $F$ is non-increasing, $0\le F\le1$ and $F(0)=1$.
\item $F(\rho)>0$ if $\rho<1$, and $F(\rho)=0$ if $\rho\ge1$.
\item $F(\rho)\ge1-3\cdot2^{-2/3}\rho^{1/3}$ for every $\rho\ge0$, and $3\cdot2^{-2/3}<1.89$.
\item $F(1/64)\ge9/16$ and $F(1/9)\ge5/18$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For each fixed $a\in(0,1)$ the function $\rho\mapsto(1-a)(1-\sqrt{\rho/a})_+$ is non-increasing with values in $[0,1)$; a supremum of such functions is non-increasing with values in $[0,1]$. At $\rho=0$ the supremum of $1-a$ over $0<a<1$ is $1$.

(ii) If $\rho<1$, every $a$ with $\rho<a<1$ gives a positive value. If $\rho\ge1$ then $\rho/a>1$ for every $a\in(0,1)$, so every term is $0$.

(iii) For $\rho=0$ this is (i). Let $\rho>0$ and put $a=(\rho/4)^{1/3}=2^{-2/3}\rho^{1/3}$ and $b=\sqrt{\rho/a}=2^{1/3}\rho^{1/3}$, so that $a+b=3\cdot2^{-2/3}\rho^{1/3}$. If $a+b\ge1$ the claimed lower bound is at most $0\le F(\rho)$. If $a+b<1$ then $0<a<1$ and $0<b<1$, and $F(\rho)\ge(1-a)(1-b)=1-a-b+ab\ge1-a-b$. Finally $2^{2/3}>1.5874$ gives $3\cdot2^{-2/3}<1.89$.

(iv) For $\rho=1/64$ take $a=1/4$: $\sqrt{\rho/a}=1/4$ and $(3/4)(3/4)=9/16$. For $\rho=1/9$ take $a=4/9$: $\sqrt{\rho/a}=1/2$ and $(5/9)(1/2)=5/18$.
\end{proof}

\section{The flattening lemma}\label{sec:flat}

\begin{lemma}[flattening]\label{lem:flat}
Let $U\subseteq\R^p$ be a linear subspace of dimension $r\ge1$ and let $\varepsilon>0$. There are $w\in[0,1]^p$ and a set $R\subseteq[p]$ with $|R|\le r/\varepsilon$ such that $w_x=1$ for every $x\notin R$ and, for every $u\in U$ and every $x\in[p]$,
\begin{equation}\label{eq:flat}
w_x\,u(x)^2\ \le\ \varepsilon\sum_{x'\in[p]}w_{x'}\,u(x')^2.
\end{equation}
\end{lemma}

The weights are limits, as $\delta\to0$ along a subsequence, of the numbers $e^{\xi_x}$, where $\xi$ is a minimizer of a function with a ridge term $\delta I_r$ (Step~1 below): at a minimizer, the first-order conditions say that every ridge leverage score $\tau_x=e^{\xi_x}v_x^{\top}N^{-1}v_x$ (notation below) is at most $\varepsilon$, with equality on the rows whose weight is below $1$, and these scores sum to at most $r$; hence at most $r/\varepsilon$ weights are below $1$.

\begin{proof}
\emph{Case $\varepsilon\ge1$.} Take $w=\one$ and $R=\emptyset$: $u(x)^2\le\norm u_2^2\le\varepsilon\norm u_2^2$.

\emph{Case $\varepsilon<1$.} Let $V\in\R^{p\times r}$ have orthonormal columns that span $U$, and let $v_x\in\R^r$ be row $x$ of $V$. Every $u\in U$ is $u=Vz$ for some $z\in\R^r$, and then $u(x)=\ip{v_x}{z}$.

\emph{Step 1: a minimization for each $\delta>0$.} Fix $\delta>0$. For $\xi\in(-\infty,0]^p$ put
\[
M_\xi=\sum_{x}e^{\xi_x}v_xv_x^{\top},\qquad h(\xi)=\log\det(M_\xi+\delta I_r)-\varepsilon\sum_x\xi_x.
\]
The matrix $M_\xi$ is positive semidefinite, so $\det(M_\xi+\delta I_r)\ge\delta^r$ and $h(\xi)\ge r\log\delta+\varepsilon\sum_x|\xi_x|$. Hence the set $\{\xi\le0:\ h(\xi)\le h(0)\}$ is bounded; it is closed because $h$ is continuous, and it contains $0$. So $h$ attains its minimum over $(-\infty,0]^p$ at some point $\xi$, which we fix.

\emph{Step 2: first-order conditions.} Write $N=M_\xi+\delta I_r$, a positive definite matrix. By Jacobi's formula for the derivative of a determinant,
\[
\frac{\partial h}{\partial \xi_x}=\tr\bigl(N^{-1}e^{\xi_x}v_xv_x^{\top}\bigr)-\varepsilon=\tau_x-\varepsilon,\qquad\tau_x:=e^{\xi_x}\,v_x^{\top}N^{-1}v_x\ \ge0.
\]
If $\xi_x<0$, the point $\xi$ is a minimum of $h$ in an open interval of the coordinate $\xi_x$, so $\tau_x=\varepsilon$. If $\xi_x=0$, then $h(\xi-\lambda e_x)\ge h(\xi)$ for every $\lambda>0$, so the partial derivative at $\xi$ is at most $0$ and $\tau_x\le\varepsilon$. Thus $\tau_x\le\varepsilon$ for every $x$, with equality whenever $\xi_x<0$.

\emph{Step 3: few negative coordinates.} We have $\sum_x\tau_x=\tr(N^{-1}M_\xi)=\sum_{i=1}^r\mu_i/(\mu_i+\delta)\le r$, where $\mu_1,\dots,\mu_r\ge0$ are the eigenvalues of $M_\xi$. Each $x$ with $\xi_x<0$ contributes $\varepsilon$ to the sum, so $|\{x:\xi_x<0\}|\le r/\varepsilon$.

\emph{Step 4: a pointwise bound.} For $z\in\R^r$, the Cauchy--Schwarz inequality gives $\ip{v_x}{z}^2=\ip{N^{-1/2}v_x}{N^{1/2}z}^2\le(v_x^{\top}N^{-1}v_x)(z^{\top}Nz)$. Multiplying by $e^{\xi_x}$ and using $\tau_x\le\varepsilon$,
\begin{equation}\label{eq:delta}
e^{\xi_x}\ip{v_x}{z}^2\ \le\ \varepsilon\Bigl(\sum_{x'}e^{\xi_{x'}}\ip{v_{x'}}{z}^2+\delta\norm z_2^2\Bigr)\qquad\text{for all }x\in[p],\ z\in\R^r.
\end{equation}

\emph{Step 5: $\delta\to0$.} For $k=1,2,\dots$ let $\xi^{(k)}$ be the point fixed in Step~1 for $\delta=1/k$, and put $w^{(k)}_x=e^{\xi^{(k)}_x}\in(0,1]$ and $R_k=\{x:w^{(k)}_x<1\}$, so $|R_k|\le r/\varepsilon$ by Step~3. There are finitely many subsets of $[p]$ and $[0,1]^p$ is compact, so along a subsequence $R_k$ equals a fixed set $R$ and $w^{(k)}$ converges to some $w\in[0,1]^p$. Then $|R|\le r/\varepsilon$ and $w_x=1$ for $x\notin R$. For fixed $x$ and $z$, the limit of~\eqref{eq:delta} along the subsequence is $w_x\ip{v_x}{z}^2\le\varepsilon\sum_{x'}w_{x'}\ip{v_{x'}}{z}^2$, which is~\eqref{eq:flat} for $u=Vz$.
\end{proof}

\section{The weighted form and the projection theorem}\label{sec:weighted}

\begin{theorem}[weighted form]\label{thm:weighted}
Let $S\in\{-1,1\}^{p\times q}$ and $\sigma\ge\norm S$. Let $U\subseteq\R^p$ be a linear subspace of dimension $r\ge0$, $P$ the orthogonal projection onto $U^\perp$, and $\varepsilon>0$. There are a set $R\subseteq[p]$ with $|R|\le r/\varepsilon$ and numbers $t_y\ge0$, $y\in[q]$, with $\sum_yt_y^2\le\varepsilon r\sigma^2$, all depending only on $S$, $U$ and $\varepsilon$, such that the following holds. For every $p\times q$ matrix $M\ge0$ and every $p\times q$ matrix $A$ with $S\circ A\ge M$,
\[
\sigma\,\tn{PA}\ \ge\ \sum_{y}(1-t_y)_+\,m_y\ \ge\ \norm m_1-\sigma\sqrt{\varepsilon r}\,\norm m_2,\qquad\text{where }m_y:=\sum_{x\notin R}M_{xy}.
\]
\end{theorem}

\begin{proof}
\emph{Case $r=0$.} Then $P=I$. Put $R=\emptyset$ and $t_y=0$. By (T1), $\sigma\tn A\ge\norm S\tn A\ge\ip SA=\sum_{x,y}S_{xy}A_{xy}\ge\sum_{x,y}M_{xy}=\norm m_1$.

\emph{Case $r\ge1$.} Let $w$ and $R$ be given by Lemma~\ref{lem:flat} for $U$ and $\varepsilon$. Put $\lambda_x=\sqrt{w_x}$ and $\Delta=\operatorname{diag}(\lambda)$, so $\norm\Delta\le1$ and $\lambda_x=1$ for $x\notin R$. Let $\tilde U=\Delta U=\{\Delta u:u\in U\}$, a subspace of dimension at most $r$, and let $\tilde Q$ and $\tilde P=I-\tilde Q$ be the orthogonal projections onto $\tilde U$ and $\tilde U^\perp$. Define
\[
t_y=\sqrt\varepsilon\,\norm{\tilde Qs_y}_2\qquad(y\in[q]).
\]
These depend only on $S$, $U$ and $\varepsilon$ (through the choice of $w$).

\emph{Plan.} The rows of $A$ are multiplied by the weights $\lambda_x$, which turns the subspace $U$ into the flat subspace $\tilde U$. Each weighted column $\tilde a_y$ splits into its part $\tilde b_y$ in $\tilde U$ and its part $\tilde c_y$ orthogonal to $\tilde U$. Step~A shows that the matrix $\tilde C$ of the parts $\tilde c_y$ has trace norm at most $\tn{PA}$; Step~B uses flatness to show that $\tilde b_y$ is short, so that $\ip{s_y}{\tilde c_y}$ is at least the fraction $1-t_y$ of $\norm{\tilde a_y}_1$; Step~C sums over those columns and applies trace-norm duality; Step~D is the Cauchy--Schwarz inequality.

\emph{Flatness of $\tilde U$.} Every $b\in\tilde U$ is $b=\Delta u$ with $u\in U$, so by~\eqref{eq:flat}, $b(x)^2=w_xu(x)^2\le\varepsilon\sum_{x'}w_{x'}u(x')^2=\varepsilon\norm b_2^2$. Hence
\begin{equation}\label{eq:flatU}
\norm b_\infty\le\sqrt\varepsilon\,\norm b_2\qquad\text{for every }b\in\tilde U.
\end{equation}

\emph{The bound on $\sum_yt_y^2$.} Let $g_1,\dots,g_k$ be an orthonormal basis of $\tilde U$, $k\le r$. Then $\sum_y\norm{\tilde Qs_y}_2^2=\norm{\tilde QS}_F^2=\sum_{i=1}^k\norm{S^{\top}g_i}_2^2\le k\norm S^2\le r\sigma^2$, so $\sum_yt_y^2\le\varepsilon r\sigma^2$.

Now let $M\ge0$ and $S\circ A\ge M$. Put $\tilde A=\Delta A$, with columns $\tilde a_y$, and $\tilde C=\tilde P\tilde A$, with columns $\tilde c_y=\tilde a_y-\tilde b_y$, where $\tilde b_y:=\tilde Q\tilde a_y\in\tilde U$.

\emph{Step A: $\tn{PA}\ge\tn{\tilde C}$.} By (T2), $\tn{PA}\ge\tn{\Delta PA}\ge\tn{\tilde P\Delta PA}$. Let $Q=I-P$ be the projection onto $U$. Then $\Delta PA=\Delta A-\Delta QA$, and every column of $\Delta QA$ lies in $\Delta U=\tilde U$, so $\tilde P\Delta QA=0$ and $\tilde P\Delta PA=\tilde P\Delta A=\tilde C$.

\emph{Step B: a bound for each column.} Fix $y$. Since $\tilde b_y$ is the orthogonal projection of $\tilde a_y$ onto $\tilde U$, $\norm{\tilde b_y}_2^2=\ip{\tilde a_y}{\tilde b_y}\le\norm{\tilde a_y}_1\norm{\tilde b_y}_\infty\le\sqrt\varepsilon\,\norm{\tilde a_y}_1\norm{\tilde b_y}_2$ by~\eqref{eq:flatU}; dividing by $\norm{\tilde b_y}_2$ when $\tilde b_y\ne0$, and directly when $\tilde b_y=0$,
\[
\norm{\tilde b_y}_2\le\sqrt\varepsilon\,\norm{\tilde a_y}_1.
\]
Each coordinate of $\tilde a_y$ satisfies $S_{xy}\tilde a_y(x)=\lambda_xS_{xy}A_{xy}\ge\lambda_xM_{xy}\ge0$, so $\norm{\tilde a_y}_1=\ip{s_y}{\tilde a_y}$. Therefore
\[
\norm{\tilde a_y}_1=\ip{s_y}{\tilde b_y}+\ip{s_y}{\tilde c_y}=\ip{\tilde Qs_y}{\tilde b_y}+\ip{s_y}{\tilde c_y}\le\norm{\tilde Qs_y}_2\cdot\sqrt\varepsilon\,\norm{\tilde a_y}_1+\ip{s_y}{\tilde c_y},
\]
that is,
\begin{equation}\label{eq:col}
(1-t_y)\,\norm{\tilde a_y}_1\ \le\ \ip{s_y}{\tilde c_y}\qquad\text{for every }y\in[q].
\end{equation}

\emph{Step C: summing over the good columns.} Let $G=\{y:t_y<1\}$. Summing~\eqref{eq:col} over $y\in G$ and using (T1) and (T3),
\[
\sum_{y\in G}(1-t_y)\norm{\tilde a_y}_1\le\sum_{y\in G}\ip{s_y}{\tilde c_y}=\ip{S_G}{\tilde C_G}\le\norm{S_G}\,\tn{\tilde C_G}\le\sigma\,\tn{\tilde C}\le\sigma\,\tn{PA},
\]
the last step by Step~A. For every $y$, $\norm{\tilde a_y}_1=\sum_x\lambda_x|A_{xy}|\ge\sum_{x\notin R}|A_{xy}|\ge\sum_{x\notin R}M_{xy}=m_y$, because $\lambda_x=1$ off $R$ and $|A_{xy}|\ge S_{xy}A_{xy}\ge M_{xy}$. Since $(1-t_y)_+=0$ for $y\notin G$, this proves $\sigma\tn{PA}\ge\sum_y(1-t_y)_+m_y$.

\emph{Step D: the second inequality.} As $m_y\ge0$, $\sum_y(1-t_y)_+m_y\ge\sum_y(1-t_y)m_y\ge\norm m_1-\norm t_2\norm m_2$ by the Cauchy--Schwarz inequality, and $\norm t_2\le\sigma\sqrt{\varepsilon r}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:proj}]
Apply Theorem~\ref{thm:weighted} with $M=J$. If $r=0$ it gives $\sigma\tn A\ge pq=pq\,F(0)$. Let $r\ge1$, put $\rho=r^2\sigma^2/(pq)$, fix $a\in(0,1)$ and take $\varepsilon=r/(ap)$. Then $|R|\le r/\varepsilon=ap$, so $m_y=p-|R|\ge(1-a)p$ for every $y$, and
\[
\sum_y(1-t_y)_+\ \ge\ \Bigl(\sum_y(1-t_y)\Bigr)_+\ \ge\ \bigl(q-\sqrt q\,\norm t_2\bigr)_+\ \ge\ \bigl(q-\sqrt q\,\sigma\sqrt{\varepsilon r}\bigr)_+=q\bigl(1-\sqrt{\rho/a}\,\bigr)_+,
\]
because $\sqrt{\varepsilon r}=r/\sqrt{ap}$ and hence $\sqrt q\,\sigma\sqrt{\varepsilon r}=\sqrt q\,\sigma r/\sqrt{ap}=q\sqrt{r^2\sigma^2/(apq)}=q\sqrt{\rho/a}$. Hence $\sigma\tn{PA}\ge(1-a)p\cdot q(1-\sqrt{\rho/a})_+$ for every $a\in(0,1)$, and the supremum over $a$ is $pq\,F(\rho)$.
\end{proof}

\section{The main theorem, its end points, and a dual certificate}\label{sec:dual}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $U$ be the column space of $A$, of dimension $r=\rank A\le d$, and $P$ the orthogonal projection onto $U^\perp$. Then $PA=0$, so $P(A+B)=PB$. Theorem~\ref{thm:proj}, applied to the matrix $A+B$, and Lemma~\ref{lem:F}(i) give
\[
\tn{PB}\ \ge\ \frac{pq}{\sigma}F\Bigl(\frac{r^2\sigma^2}{pq}\Bigr)\ \ge\ \frac{pq}{\sigma}F\Bigl(\frac{d^2\sigma^2}{pq}\Bigr).
\]
By (T2), $\tn{PB}\le\tn B$, and by Lemma~\ref{lem:tr}, $\tn B\le\sqrt{pq}\,\gtwo(B)$. Dividing by $\sqrt{pq}$ gives the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ends}]
(i) For $d=0$ the matrix $A$ is $0$, so $\mc_0(S)=\mc(S)$. If $d\ge\sr(S)$, take $A_0$ of rank $\sr(S)$ with $S\circ A_0>0$ and put $A=A_0/\min_{x,y}S_{xy}(A_0)_{xy}$ and $B=0$; then $S\circ(A+B)\ge1$ and $\gtwo(B)=0$. Conversely, if $\mc_d(S)=0$ there are $A$ of rank at most $d$ and $B$ with $S\circ(A+B)\ge1$ and $\gtwo(B)\le1/2$; then $|B_{xy}|\le1/2$, so $S\circ A\ge1/2>0$ and $\sr(S)\le d$.

(ii) The first inequality is Theorem~\ref{thm:main} with $\sigma=\norm S$, where $d^2\sigma^2/(pq)=d^2/D^2$. The second is Lemma~\ref{lem:F}(iii).

(iii) At $d=0$, $F(0)=1$ and $\mc_0=\mc$. If $d<D$ is an integer, then $F(d^2/D^2)>0$ by Lemma~\ref{lem:F}(ii), so $\mc_d(S)>0$ and $d<\sr(S)$ by (i). So no integer below $D$ is at least $\sr(S)$, that is $\sr(S)\ge D$.
\end{proof}

The lower bound of Theorem~\ref{thm:proj} is witnessed by a single matrix $Z$ that works against every $A$ at once.

\begin{theorem}[dual certificate]\label{thm:dual}
Let $S\in\{-1,1\}^{p\times q}$, let $U\subseteq\R^p$ be a linear subspace, $Q$ the orthogonal projection onto $U$ and $P=I-Q$. For every real $p\times q$ matrix $M$,
\[
\inf\{\tn{PA}:\ S\circ A\ge M\}\ =\ \max\{\ip{S\circ M}{Z}:\ QZ=0,\ S\circ Z\ge0,\ \norm Z\le1\}.
\]
In particular, if $\sigma\ge\norm S$ and $r=\dim U$, there is a $p\times q$ matrix $Z$ whose columns are all orthogonal to $U$, with $S\circ Z\ge0$, $\norm Z\le1$ and
\[
\ip SZ\ \ge\ \frac{pq}{\sigma}\cdot F\Bigl(\frac{r^2\sigma^2}{pq}\Bigr).
\]
\end{theorem}

The maximizing $Z$ depends on $M$. The condition $QZ=0$ says that every column of $Z$ is orthogonal to $U$.

The proof is in Appendix~\ref{app:dual}; it combines Theorem~\ref{thm:proj} with the strict separation theorem for convex sets.

\section{Applications}\label{sec:apps}

\subsection{Hadamard matrices}

A \emph{Hadamard matrix of order $n$} is an $n\times n$ sign matrix $S$ with $SS^{\top}=nI$; then $\norm S=\sqrt n$ and $D=\sqrt{pq}/\norm S=\sqrt n$. The Sylvester matrices $H_N$, with $H_N[x,y]=(-1)^{\ip xy}$ for $x,y\in\{0,1\}^N$, where $\ip xy=\sum_ix_iy_i$, and $n=2^N$, are examples.

\begin{corollary}\label{cor:had}
Let $S$ be a Hadamard matrix of order $n$.
\begin{enumerate}[(a),nosep]
\item For every integer $d\ge0$,
\[
\sqrt n\,\Bigl(1-3\cdot2^{-2/3}\bigl(d/\sqrt n\bigr)^{2/3}\Bigr)\ \le\ \sqrt n\cdot F(d^2/n)\ \le\ \mc_d(S)\ \le\ \sqrt n.
\]
\item For every subspace $U\subseteq\R^n$ with $\dim U\le\sqrt n/3$ there is an $n\times n$ matrix $Z$ whose columns are all orthogonal to $U$, with $S\circ Z\ge0$, $\norm Z\le1$ and $\ip SZ\ge\frac5{18}n^{3/2}$. If $\dim U\le\sqrt n/8$, the same holds with $\frac9{16}$ in place of $\frac5{18}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The two lower bounds are Corollary~\ref{cor:ends}(ii) with $D=\sqrt n$. For the upper bound take $A=0$ and $B=S$: writing $S_{xy}=\ip{e_x}{v_y}$ with $e_x$ the standard basis vectors and $v_y$ the columns of $S$, of length $\sqrt n$, gives $\gtwo(S)\le\sqrt n$.

(b) Here $pq/\sigma=n^{3/2}$ and $r^2\sigma^2/(pq)=r^2/n$ with $r=\dim U$. If $r\le\sqrt n/3$ then $F(r^2/n)\ge F(1/9)\ge5/18$, and if $r\le\sqrt n/8$ then $F(r^2/n)\ge F(1/64)\ge9/16$, by Lemma~\ref{lem:F}(i) and (iv). Apply Theorem~\ref{thm:dual}.
\end{proof}

By (a), $\mc_d(S)=(1-O((d/\sqrt n)^{2/3}))\sqrt n$: for a Hadamard matrix, $d=o(\sqrt n)$ free coordinates lower the margin complexity $\sqrt n$ by a factor $1-o(1)$ at most, while $d=\sr(S)$ coordinates lower it to $0$, and $\sr(S)\ge\sqrt n$ by~\eqref{eq:forster}.

\subsection{Margins with a few free features}

\begin{corollary}\label{cor:learn}
Let $S\in\{-1,1\}^{p\times q}$, $\sigma\ge\norm S$, let $d\ge0$ be an integer and $\gamma>0$. Suppose there are vectors $\alpha_x,\varphi_y\in\R^d$ and vectors $\beta_x,\psi_y$ in a real Hilbert space with $\norm{\beta_x}\le1$ and $\norm{\psi_y}\le1$ such that
\[
S_{xy}\bigl(\ip{\alpha_x}{\varphi_y}+\ip{\beta_x}{\psi_y}\bigr)\ \ge\ \gamma\qquad\text{for all }x\in[p],\ y\in[q].
\]
Then $\gamma\cdot F(d^2\sigma^2/(pq))\le\sigma/\sqrt{pq}$. For $S=H_N$ and $\sigma=\norm{H_N}=2^{N/2}$ this reads $\gamma\cdot F(d^2/2^N)\le2^{-N/2}$.
\end{corollary}

\begin{proof}
Let $A=(\ip{\alpha_x}{\varphi_y}/\gamma)_{x,y}$, of rank at most $d$, and $B=(\ip{\beta_x}{\psi_y}/\gamma)_{x,y}$. The vectors $\beta_x,\psi_y$ span a subspace of finite dimension $k$; in an orthonormal basis of it they become vectors in $\R^k$ of length at most $1$ (if $k=0$, all of them are $0$ and we use the zero vectors of $\R^1$), so $\gtwo(B)\le1/\gamma$. As $S\circ(A+B)\ge1$, Theorem~\ref{thm:main} gives $1/\gamma\ge(\sqrt{pq}/\sigma)F(d^2\sigma^2/(pq))$.
\end{proof}

No bound is put on the vectors $\alpha_x,\varphi_y$. With $d=0$ and $\sigma=\norm S$ the corollary is the margin bound $\gamma\le\norm S/\sqrt{pq}$ of~\eqref{eq:mc}; for $d\sigma<\sqrt{pq}$ it gives $\gamma\le\sigma/(\sqrt{pq}\,F(d^2\sigma^2/(pq)))$, and for $d\sigma\ge\sqrt{pq}$ it gives nothing.

\subsection{Low-rank approximations with bounded errors}\label{sec:rigid}

\begin{theorem}\label{thm:rigid}
Let $S\in\{-1,1\}^{p\times q}$, $\sigma\ge\norm S$, let $d\ge0$ be an integer and $\eta\ge0$ a real number. Let $A$ be a $p\times q$ matrix of rank at most $d$ and $E\subseteq[p]\times[q]$ a set of entries such that
\[
S_{xy}A_{xy}\ge1\ \text{ for }(x,y)\notin E\qquad\text{and}\qquad S_{xy}A_{xy}\ge-\eta\ \text{ for }(x,y)\in E.
\]
Put $\phi=F(d^2\sigma^2/(pq))$, $E_x=\{y:(x,y)\in E\}$ and $E^y=\{x:(x,y)\in E\}$, and let $1_E$ be the $0/1$ indicator matrix of $E$. Then
\begin{enumerate}[(a),nosep]
\item $|E|\ \ge\ \dfrac{\phi^2\,p^2q^2}{(1+\eta)^2\,\sigma^2\min(p,q)}$;
\item $\displaystyle\sum_{x}\sqrt{|E_x|}\ \ge\ \frac{\phi\,pq}{(1+\eta)\sigma}$ and $\displaystyle\sum_{y}\sqrt{|E^y|}\ \ge\ \frac{\phi\,pq}{(1+\eta)\sigma}$;
\item $\gtwo(S\circ1_E)\ \ge\ \dfrac{\phi\sqrt{pq}}{(1+\eta)\sigma}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Put $B=(1+\eta)\,S\circ1_E$. Off $E$, $S\circ(A+B)=S\circ A\ge1$; on $E$, $S_{xy}(A_{xy}+B_{xy})=S_{xy}A_{xy}+1+\eta\ge1$. By Theorem~\ref{thm:main}, $\tn B\ge(pq/\sigma)\phi$ and $\gtwo(B)\ge(\sqrt{pq}/\sigma)\phi$.

(a) $\tn B\le\sqrt{\rank B}\,\norm B_F\le\sqrt{\min(p,q)}\cdot(1+\eta)\sqrt{|E|}$; square and rearrange.

(b) $B$ is the sum over $x$ of the matrices that keep row $x$ of $B$ and are $0$ elsewhere; each has rank at most one and trace norm $(1+\eta)\sqrt{|E_x|}$, the length of row $x$. The triangle inequality gives $\tn B\le(1+\eta)\sum_x\sqrt{|E_x|}$. Likewise $B$ is the sum over $y$ of the matrices that keep column $y$ of $B$ and are $0$ elsewhere, each of rank at most one and trace norm $(1+\eta)\sqrt{|E^y|}$, so $\tn B\le(1+\eta)\sum_y\sqrt{|E^y|}$.

(c) $\gtwo(B)=(1+\eta)\gtwo(S\circ1_E)$.
\end{proof}

\paragraph{Comparison with known counts.} For a $p\times q$ sign matrix $S$, an integer $d\ge1$ with $d\norm S\le\sqrt{pq}$, and a matrix $A'$ of rank at most $d$, Forster and Simon \cite[Lemmas~8 and~9 and Corollary~10]{FS06} show that $A'$ differs in sign from $S$ (an entry $0$ counting as a difference) in at least $(\sqrt{pq}/d-\norm S)^2/4$ entries, with no bound on the size of any entry; for a Hadamard matrix of order $n$ this is $(n/d-\sqrt n)^2/4$, which is $n$ at $d=\sqrt n/3$. For an $n\times n$ sign matrix $S$ and a matrix $A'$ of rank at most $d$ with $1\le|A'_{xy}|\le\bar\theta$ for all $x,y$, Lokam \cite{Lok01} (as stated in \cite[Theorem~1.6]{Ras16}) shows that $A'$ differs in sign from $S$ in at least $(n^2/\bar\theta-d\norm S^2)/4$ entries, and Rashtchian \cite[Theorem~1.7]{Ras16} in at least $n^2/(\bar\theta+1)-n\sqrt d\,\norm S\,\bar\theta/(\bar\theta+1)$ entries. Theorem~\ref{thm:rigid} is incomparable with both (neither it nor they imply the other). Its set $E$ must contain every entry with $S_{xy}A_{xy}<1$, in particular every entry where $A$ differs in sign from $S$ (an entry $0$ included); the theorem needs the one-sided bound $\eta$ on the entries in $E$ and no upper bound on the other entries, and for a Hadamard matrix of order $n$, $\eta=1$ and $d\le\sqrt n/3$ it gives $|E|\ge\frac{25}{1296}n^2$ (Corollary~\ref{cor:hadrigid}(b)), and $|E|>n^2/21$ when $n\ge16$ (Corollary~\ref{cor:linhad}). For $d=1$, and for $d=2$ when $n\ge256$, the counts of Corollary~\ref{cor:linhad} also follow from \cite[Corollary~10]{FS06}, since $|E|$ is at least the number of sign differences and $(n/d-\sqrt n)^2/4>n^2/21$ in these cases.

\paragraph{Entries bounded above and below.} Version~1 of this note also stated the case of Theorem~\ref{thm:rigid} where $S$ is a Hadamard matrix of order $n$ and $1\le|A'_{xy}|\le\bar\theta$ for all $x,y$: with $\eta=\bar\theta$ and $E$ the set of sign differences it gives at least $F(d^2/n)^2n^2/(1+\bar\theta)^2$ sign differences. Here $d\ge1$, since a matrix of rank $0$ cannot have $|A'_{xy}|\ge1$. This count is never more than the largest of $0$, the bound of Lokam above, and (when $d\le\sqrt n$) the bound of Forster and Simon above. Put $x=d/\sqrt n$. If $x\ge1$, then $F(x^2)=0$ by Lemma~\ref{lem:F}(ii). If $x<1$ and $\bar\theta\le\sqrt n$, then $F(x^2)\le1-x$ (every term in Definition~\ref{def:F} has $\sqrt{x^2/a}\ge x$), $F(x^2)^2\le1-x$ and $(1+\bar\theta)^2\ge4\bar\theta$ bound the count by $n^2(1-x)/(4\bar\theta)$, and this is at most $(n^2/\bar\theta-dn)/4$ because $xn^2/\bar\theta\ge xn^2/\sqrt n=dn$. If $x<1$ and $\bar\theta>\sqrt n$, write $a=b^2$ in Definition~\ref{def:F}; the terms with $b\le x$ are $0$, and for $x<b<1$ the inequality between the arithmetic and geometric means gives $(1-a)(1-x/b)=(1-b)(b-x)\,\frac{1+b}{b}\le\frac{(1-x)^2}{4}\cdot\frac{1+x}{x}\le\frac{1-x}{4x}$. So the count is at most $\frac{n^2(1-x)^2}{16x^2(1+\bar\theta)^2}\le\frac{n(1-x)^2}{4x^2}=\frac14\bigl(\sqrt{pq}/d-\norm S\bigr)^2$, as $n<(1+\bar\theta)^2$.

\begin{corollary}\label{cor:hadrigid}
Let $S$ be a Hadamard matrix of order $n$ and let $A$, $E$, $\phi=F(d^2/n)$ be as in Theorem~\ref{thm:rigid} with $\eta=1$.
\begin{enumerate}[(a),nosep]
\item $|E|\ge\phi^2n^2/4$ and $\max_x|E_x|\ge\phi^2n/4$; for every real $\tau$ with $0\le\tau<\phi/2$, at least $(\phi/2-\tau)n$ rows $x$ have $|E_x|\ge\tau^2n$.
\item If $d\le\sqrt n/3$ then $|E|\ge\frac{25}{1296}n^2>n^2/52$ and $\max_x|E_x|\ge\frac{25}{1296}n$. If $d\le\sqrt n/8$ then $|E|\ge\frac{81}{1024}n^2$.
\end{enumerate}
\end{corollary}

\begin{proof}
Here $p=q=n$ and $\sigma=\sqrt n$. (a) Theorem~\ref{thm:rigid}(a) gives $|E|\ge\phi^2n^4/(4\cdot n\cdot n)$. Theorem~\ref{thm:rigid}(b) gives $\sum_x\sqrt{|E_x|/n}\ge\phi n/2$. Every term is at most $1$. If $k$ rows have $\sqrt{|E_x|/n}\ge\tau$, the sum is at most $k+(n-k)\tau\le k+n\tau$, so $k\ge(\phi/2-\tau)n$. Some term is at least the average $\phi/2$, which gives $\max_x|E_x|\ge\phi^2n/4$.

(b) By Lemma~\ref{lem:F}(i) and (iv), $\phi\ge5/18$ for $d\le\sqrt n/3$ and $\phi\ge9/16$ for $d\le\sqrt n/8$; $(5/18)^2/4=25/1296$, $(9/16)^2/4=81/1024$, and $52\cdot25=1300>1296$.
\end{proof}

\begin{remark}[the bound on the size of the errors is needed]\label{rem:needed}
In Theorem~\ref{thm:rigid} the wrong entries are bounded by $\eta$ in the units in which the correct entries are at least $1$. For Sylvester matrices this cannot be dropped. For a real $\kappa\ge0$, the \emph{$\kappa$-approximate sign rank} of a sign matrix $S$ \cite[Definition~1.1]{BHKR26} is the least $k$ for which there are vectors $v_y\in\R^k$ such that for every row $x$ and every probability distribution $\mu$ on the columns some $u_x\in\R^k$ has $\Pr_{y\sim\mu}[\operatorname{sign}\ip{u_x}{v_y}\ne S_{xy}]\le\kappa$. Bindua, Hatami, Karimi and Robere \cite[Theorem~1.6]{BHKR26} prove that for every fixed $\kappa\in(0,\frac12)$ the $\kappa$-approximate sign rank of $H_N$ is at most $N^{O(\sqrt N\log(1/\kappa))}$. Take $\mu$ uniform for every row. The matrix $A$ with $A_{xy}=\ip{u_x}{v_y}$ then has rank at most $N^{O(\sqrt N\log(1/\kappa))}$, and in each row its sign differs from that of $H_N$ in at most $\kappa2^N$ entries (an entry $0$ counts as wrongly signed, since $\operatorname{sign}0=0$). As $\kappa<\frac12$, each row has a correctly signed entry; multiply each row by the positive number that makes the smallest absolute value of its correctly signed entries equal to $1$, which changes neither the rank nor the signs. Write $n=2^N$. Since $\sqrt N\log N=o(N)$, for every fixed $\kappa$ and all sufficiently large $N$ the rank is at most $\sqrt n/3$; this is the only place where $N$ must be large. Let $E$ be the set of wrongly signed entries and $\eta$ the largest absolute value of an entry of $A$ in $E$ ($\eta=0$ if $E$ is empty). The hypotheses of Theorem~\ref{thm:rigid} hold with $d=\lfloor\sqrt n/3\rfloor$ and this $\eta$, and $\phi\ge F(1/9)\ge5/18$ by Lemma~\ref{lem:F}(i) and (iv). Theorem~\ref{thm:rigid}(a) gives $\kappa n^2\ge|E|\ge(5/18)^2\,n^2/(1+\eta)^2$; in particular $E$ is not empty, and
\[
\eta\ \ge\ \frac{5}{18\sqrt\kappa}-1.
\]
So some wrongly signed entry of $A$ is at least $5/(18\sqrt\kappa)-1$ times as large in absolute value as the smallest correctly signed entry of its row, which is a positive factor for $\kappa<25/324$. Without a bound on the wrong entries the conclusion of Corollary~\ref{cor:hadrigid}(b) fails: for $\kappa<25/1296$ this $A$ has rank at most $\sqrt n/3$ and $|E|\le\kappa n^2<\frac{25}{1296}n^2$.
\end{remark}

\section{A loss linear in the rank}\label{sec:lin}

The loss in Theorem~\ref{thm:proj} satisfies $\rho^{1/3}\le1-F(\rho)\le1.89\,\rho^{1/3}$ for $0\le\rho\le1$: the upper bound is Lemma~\ref{lem:F}(iii), and for the lower bound every term of Definition~\ref{def:F} with $b=\sqrt{\rho/a}<1$ has $1-(1-a)(1-b)\ge\max(a,b)\ge\rho^{1/3}$, since $\max(a,b)^3\ge ab^2=\rho$, while the other terms are $0$. A second estimate, with an explicit dual certificate built from the weights of Lemma~\ref{lem:flat}, gives a loss of order $\sqrt\rho=r\sigma/\sqrt{pq}$.

\begin{theorem}[linear loss]\label{thm:lin}
Let $S\in\{-1,1\}^{p\times q}$ and $\sigma\ge\norm S$. Let $U\subseteq\R^p$ be a linear subspace of dimension $r\ge1$, let $P$ be the orthogonal projection onto $U^\perp$, and put $\rho=r^2\sigma^2/(pq)$. For every $a\in(0,1)$, every $p\times q$ matrix $A$ with $S\circ A\ge1$ satisfies
\[
\sigma\,\tn{PA}\ \ge\ pq\,(1-a)\Bigl(1-\frac\rho a\Bigr)-\frac{a\,\sigma^2}{4(1-a)}.
\]
In particular,
\[
\tn{PA}\ \ge\ \frac{pq}{\sigma}\bigl(1-2\sqrt\rho\,\bigr)_+=\frac{pq}{\sigma}\Bigl(1-\frac{2r\sigma}{\sqrt{pq}}\Bigr)_+.
\]
\end{theorem}

For $r=0$ the last bound also holds, since then it reads $\tn A\ge pq/\sigma$, which is Theorem~\ref{thm:proj} with $r=0$.

\begin{proof}
\emph{Plan.} We build one matrix $Z$, with columns orthogonal to $U$, $\norm Z\le\sigma$ and $S\circ Z\ge0$, so that $\sigma\tn{PA}\ge\ip SZ$ for every $A$ with $S\circ A\ge1$ (Step~1), and then bound $\ip SZ$ from below (Step~2).

Fix $a\in(0,1)$ and put $\varepsilon=r/(ap)$. Let $w$, $R$, $\lambda_x=\sqrt{w_x}$, $\Delta=\operatorname{diag}(\lambda)$, $\tilde U=\Delta U$, $\tilde Q$, $\tilde P=I-\tilde Q$ and $t_y=\sqrt\varepsilon\,\norm{\tilde Qs_y}_2$ be as in the proof of Theorem~\ref{thm:weighted} (case $r\ge1$), for this $U$ and this $\varepsilon$. Thus $0\le\lambda_x\le1$ for every $x$, $\lambda_x=1$ for $x\notin R$, $|R|\le r/\varepsilon=ap$, $\dim\tilde U\le r$, and~\eqref{eq:flatU} holds. Put
\[
G=\{y:\ t_y\le1\},\qquad\Lambda=\sum_x\lambda_x,
\]
and let $Z$ be the $p\times q$ matrix whose column $y$ is $z_y=\Delta\tilde Ps_y$ for $y\in G$ and $z_y=0$ for $y\notin G$.

\emph{Step 1: $\sigma\tn{PA}\ge\ip SZ$.} Every column of $Z$ is orthogonal to $U$: for $u\in U$ and $v\in\R^p$, $\ip u{\Delta\tilde Pv}=\ip{\Delta u}{\tilde Pv}=0$, since $\Delta u\in\tilde U$ and $\tilde Pv\perp\tilde U$. Hence $PZ=Z$. Next, $Z=\Delta\tilde PSI'_G$, where $I'_G$ is the $q\times q$ diagonal matrix with entry $1$ at $y\in G$ and $0$ elsewhere, so $\norm Z\le\norm\Delta\norm{\tilde P}\norm S\norm{I'_G}\le\sigma$. Finally $S\circ Z\ge0$: for $y\notin G$ the column is $0$, and for $y\in G$ the vector $\tilde Qs_y$ lies in $\tilde U$, so by~\eqref{eq:flatU}, $|(\tilde Qs_y)(x)|\le\sqrt\varepsilon\,\norm{\tilde Qs_y}_2=t_y$ and
\[
S_{xy}Z_{xy}=\lambda_x\bigl(S_{xy}^2-S_{xy}(\tilde Qs_y)(x)\bigr)\ \ge\ \lambda_x(1-t_y)\ \ge\ 0.
\]
Now let $S\circ A\ge1$. Since $S_{xy}^2=1$ and $S\circ Z\ge0$, $\ip AZ=\sum_{x,y}(S_{xy}A_{xy})(S_{xy}Z_{xy})\ge\sum_{x,y}S_{xy}Z_{xy}=\ip SZ$, and $\ip AZ=\ip A{PZ}=\ip{PA}Z\le\norm Z\tn{PA}\le\sigma\tn{PA}$ by (T1).

\emph{Step 2: the value of $\ip SZ$.} For $y\in G$, $\ip{s_y}{z_y}=\ip{s_y}{\Delta s_y}-\ip{s_y}{\Delta\tilde Qs_y}=\Lambda-c_y$ with $c_y:=\ip{\Delta s_y}{\tilde Qs_y}=\ip{\tilde Q\Delta s_y}{\tilde Qs_y}$, because $\ip{s_y}{\Delta s_y}=\sum_x\lambda_xS_{xy}^2=\Lambda$ and $\tilde Q$ is symmetric with $\tilde Q^2=\tilde Q$. So
\[
\ip SZ=|G|\,\Lambda-\sum_{y\in G}c_y.
\]
Put $\mathcal E=\sum_y\norm{\tilde Qs_y}_2^2=\norm{\tilde QS}_F^2$ and $\mathcal E_G=\sum_{y\in G}\norm{\tilde Qs_y}_2^2$. As in the proof of Theorem~\ref{thm:weighted}, $\mathcal E\le r\sigma^2$.

(a) \emph{The kept columns.} By the Cauchy--Schwarz inequality, $\sum_{y\in G}c_y=\ip{\tilde Q\Delta S_G}{\tilde QS_G}\le\norm{\tilde Q\Delta S_G}_F\,\norm{\tilde QS_G}_F$. The matrix $\tilde Q\Delta S_G$ has rank at most $\dim\tilde U\le r$ and spectral norm at most $\norm{S_G}\le\sigma$ by (T3), so its Frobenius norm is at most $\sqrt r\,\sigma$. Hence $\sum_{y\in G}c_y\le\sigma\sqrt{r\,\mathcal E_G}$.

(b) \emph{The dropped columns.} Every $y\notin G$ has $\norm{\tilde Qs_y}_2^2>1/\varepsilon$, so $q-|G|\le\varepsilon\sum_{y\notin G}\norm{\tilde Qs_y}_2^2=\varepsilon(\mathcal E-\mathcal E_G)$.

(c) \emph{Combining.} We have $\Lambda\ge p-|R|\ge(1-a)p>0$. By (a) and (b),
\[
\ip SZ\ \ge\ \bigl(q-\varepsilon(\mathcal E-\mathcal E_G)\bigr)\Lambda-\sigma\sqrt{r\,\mathcal E_G}\ =\ \Lambda(q-\varepsilon\mathcal E)+\Bigl(\varepsilon\Lambda\mathcal E_G-\sigma\sqrt{r\,\mathcal E_G}\Bigr)\ \ge\ \Lambda(q-\varepsilon\mathcal E)-\frac{r\sigma^2}{4\varepsilon\Lambda},
\]
because $\varepsilon\Lambda\mathcal E_G+r\sigma^2/(4\varepsilon\Lambda)\ge2\sqrt{\mathcal E_G\,r\sigma^2/4}=\sigma\sqrt{r\,\mathcal E_G}$ by the inequality between the arithmetic and geometric means. Here $\varepsilon\mathcal E\le\varepsilon r\sigma^2=r^2\sigma^2/(ap)=q\rho/a$ and $r\sigma^2/(4\varepsilon)=ap\sigma^2/4$, so
\[
\ip SZ\ \ge\ \Lambda q\Bigl(1-\frac\rho a\Bigr)-\frac{ap\sigma^2}{4\Lambda}.
\]
If $a<\rho$, the right side of the theorem is negative and there is nothing to prove. If $a\ge\rho$, then $1-\rho/a\ge0$, and $\Lambda\ge(1-a)p$ gives $\Lambda q(1-\rho/a)\ge pq(1-a)(1-\rho/a)$ and $ap\sigma^2/(4\Lambda)\le a\sigma^2/(4(1-a))$. With Step~1 this proves the first inequality.

\emph{The second inequality.} If $\sqrt\rho\ge1/2$ its right side is $0$. Otherwise $0<\sqrt\rho<1/2$ (note $\rho>0$, as $r\ge1$ and $\sigma\ge\norm S>0$); take $a=\sqrt\rho$. Since $\sigma^2/(pq)=\rho/r^2\le\rho$ and $1-\sqrt\rho>1/2$,
\[
\frac{a\sigma^2}{4(1-a)\,pq}\ \le\ \frac{\sqrt\rho\cdot\rho}{4\cdot\frac12}\ =\ \frac{\rho^{3/2}}{2}\ <\ \rho,
\]
so the first inequality gives $\sigma\tn{PA}/(pq)\ge(1-\sqrt\rho)^2-\rho=1-2\sqrt\rho$.
\end{proof}

The certificate $Z$ in this proof is given by a formula in the flattening weights $w$ of Lemma~\ref{lem:flat}, it does not depend on $A$, and its value $\ip SZ$ witnesses the bound; Theorem~\ref{thm:dual} asserts that a certificate exists, and that it attains the infimum, without giving it. The proof of Theorem~\ref{thm:weighted} bounds $\ip{s_y}{\tilde b_y}$ column by column by $t_y\norm{\tilde a_y}_1$ (Step~B: the $\ell_1$--$\ell_\infty$ duality bounds $\norm{\tilde b_y}_2$, and the Cauchy--Schwarz inequality the pairing), and then sums the losses $t_ym_y$ with the Cauchy--Schwarz inequality (Step~D), which leads to the loss $\sqrt{\rho/a}$; here, after the same reweighting of rows, the corresponding terms $c_y$ are summed first and bounded once in Frobenius norm, and the remaining column loss is the count (b) of the columns with $t_y>1$, at most $q\rho/a$ columns, which is linear in $\rho/a$.

\begin{corollary}\label{cor:lin}
Let $S\in\{-1,1\}^{p\times q}$, $\sigma\ge\norm S$ and let $d\ge0$ be an integer. For every $p\times q$ matrix $A$ of rank at most $d$ and every $p\times q$ matrix $B$ with $S\circ(A+B)\ge1$,
\[
\gtwo(B)\ \ge\ \frac{\tn B}{\sqrt{pq}}\ \ge\ \frac{\sqrt{pq}}{\sigma}-2d.
\]
In particular $\mc_d(S)\ge D-2d$ with $D=\sqrt{pq}/\norm S$, and for a Hadamard matrix $S$ of order $n$, $\sqrt n-2d\le\mc_d(S)\le\sqrt n$ for every integer $d\ge0$.
\end{corollary}

\begin{proof}
Let $U$ be the column space of $A$, $r=\rank A\le d$, and $P$ the orthogonal projection onto $U^\perp$; then $PB=P(A+B)$. If $r=0$, then $A=0$ and Theorem~\ref{thm:proj} with $r=0$ gives $\tn B\ge pq/\sigma$. If $r\ge1$, Theorem~\ref{thm:lin} applied to $A+B$ and (T2) give $\tn B\ge\tn{PB}\ge(pq/\sigma)(1-2r\sigma/\sqrt{pq})=pq/\sigma-2r\sqrt{pq}\ge pq/\sigma-2d\sqrt{pq}$. In both cases $\tn B\ge pq/\sigma-2d\sqrt{pq}$; divide by $\sqrt{pq}$ and use Lemma~\ref{lem:tr}. The bound on $\mc_d(S)$ is the case $\sigma=\norm S$; for a Hadamard matrix $D=\sqrt n$, and the upper bound is Corollary~\ref{cor:had}(a).
\end{proof}

For Hadamard matrices Corollary~\ref{cor:lin} says that $d$ free coordinates of unbounded size lower the margin complexity $\sqrt n$ by at most $2d$, against $3\cdot2^{-2/3}d^{2/3}n^{1/6}$ from Corollary~\ref{cor:had}(a). Theorem~\ref{thm:lin} also sharpens the counts of Corollary~\ref{cor:hadrigid}(b) for $d\le\sqrt n/3$ from $\frac{25}{1296}n^2>n^2/52$ and $\frac{25}{1296}n$ to more than $n^2/21$ and $n/21$, when $n\ge16$.

\begin{corollary}\label{cor:linhad}
Let $S$ be a Hadamard matrix of order $n\ge16$, let $d$ be an integer with $0\le d\le\sqrt n/3$, and let $A$ and $E$ be as in Theorem~\ref{thm:rigid} with $\eta=1$. Then $|E|>n^2/21$ and $\max_x|E_x|>n/21$.
\end{corollary}

\begin{proof}
Here $p=q=n$, $\sigma=\sqrt n$ and $pq/\sigma=n^{3/2}$. Put $B=2\,S\circ1_E$; as in the proof of Theorem~\ref{thm:rigid}, $S\circ(A+B)\ge1$. Let $U$ be the column space of $A$, $r=\rank A\le d$, and $P$ the orthogonal projection onto $U^\perp$, so that $PB=P(A+B)$. We show $\tn B\ge\phi'n^{3/2}$ with $\phi'=4/9-1/(8n)$. If $r=0$, Theorem~\ref{thm:proj} with $r=0$ gives $\tn B\ge n^{3/2}\ge\phi'n^{3/2}$. If $r\ge1$, then $\rho=r^2/n\le1/9$, and Theorem~\ref{thm:lin} with $a=1/3$, applied to $A+B$, gives
\[
\sqrt n\,\tn B\ \ge\ \sqrt n\,\tn{PB}\ \ge\ n^2\cdot\frac23\,(1-3\rho)-\frac{n/3}{4\cdot\frac23}\ \ge\ n^2\cdot\frac23\cdot\frac23-\frac n8,
\]
that is, $\tn B\ge\phi'n^{3/2}$. As $n\ge16$, $\phi'\ge4/9-1/128=503/1152$. As in the proof of Theorem~\ref{thm:rigid}(a), $\tn B\le\sqrt n\cdot2\sqrt{|E|}$, so $|E|\ge\phi'^2n^2/4\ge\frac{503^2}{4\cdot1152^2}n^2=\frac{253009}{5308416}n^2>\frac{n^2}{21}$, since $21\cdot253009=5313189>5308416$. As in the proof of Theorem~\ref{thm:rigid}(b), $\tn B\le2\sum_x\sqrt{|E_x|}$, so $\sum_x\sqrt{|E_x|}\ge\phi'n^{3/2}/2$; some row $x$ has $\sqrt{|E_x|}\ge\phi'\sqrt n/2$, hence $|E_x|\ge\phi'^2n/4>n/21$.
\end{proof}

\section{How sharp is the bound?}

\begin{remark}\label{rem:sharp}
(i) For $r=0$, Theorem~\ref{thm:proj} says $\tn A\ge pq/\sigma$ whenever $S\circ A\ge1$. If all nonzero singular values of $S$ are equal to $\sigma$, this holds with equality for $A=S$, because then $\tn S=\norm S_F^2/\sigma=pq/\sigma$. Hadamard matrices with $\sigma=\sqrt n$ are examples.

(ii) For $r\ge1$ some loss is necessary. Let $S$ be a Hadamard matrix of order $n$, $1\le r\le n$, and $U$ the span of $r$ columns of $S$. The matrix $A=S$ has $S\circ A=J\ge1$, and $PS$ has $r$ zero columns and $n-r$ pairwise orthogonal columns of length $\sqrt n$, so
\[
\tn{PS}=(n-r)\sqrt n=n^{3/2}\,(1-r/n).
\]
Theorem~\ref{thm:proj} gives $\tn{PA}\ge n^{3/2}F(r^2/n)\ge n^{3/2}\bigl(1-3\cdot2^{-2/3}(r^2/n)^{1/3}\bigr)$ for this $U$. Theorem~\ref{thm:lin} gives $\tn{PA}\ge n^{3/2}(1-2r/\sqrt n)_+$. So for Hadamard matrices the largest factor that can stand in place of $F(r^2/n)$ in Theorem~\ref{thm:proj} lies between $\max\{F(r^2/n),(1-2r/\sqrt n)_+\}$ and $1-r/n$. The exponent $1/3$ in $F$ comes from two estimates in the proof: all of the at most $r/\varepsilon$ reweighted rows are given up, and the Cauchy--Schwarz inequality is applied to the numbers $t_y$; Theorem~\ref{thm:lin} replaces the second estimate (see the paragraph after its proof). Neither bound is claimed to be best possible.
\end{remark}

\appendix
\section{Proof of the dual certificate}\label{app:dual}

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
Write $v$ for the infimum on the left and $K_0=\{Z\in\R^{p\times q}:QZ=0,\ \norm Z\le1\}$, a compact convex set.

\emph{The right side is at most the left.} Let $Z\in K_0$ with $S\circ Z\ge0$ and let $S\circ A\ge M$. Since $S_{xy}^2=1$,
\[
\ip AZ=\sum_{x,y}(S_{xy}A_{xy})(S_{xy}Z_{xy})\ \ge\ \sum_{x,y}M_{xy}S_{xy}Z_{xy}=\ip{S\circ M}{Z}.
\]
Also $Z=PZ$, so $\ip AZ=\ip A{PZ}=\ip{PA}{Z}\le\tn{PA}$ by (T1). Hence $\ip{S\circ M}{Z}\le v$.

\emph{A matrix $Z$ that attains $v$.} If no certificate reached $v$, a separating hyperplane would give a matrix $A_0$ with $S\circ A_0\ge M$ and $\ip{A_0}{Z}<v$ for every $Z\in K_0$; the matrix $Z$ built from a singular value decomposition of $PA_0$ contradicts this. In detail: if $v=0$, take $Z=0$. Let $v>0$ and suppose that no $Z\in K_0$ has $S\circ Z\ge0$ and $\ip{S\circ M}{Z}\ge v$. Then the sets
\[
\mathcal X=\{(S\circ Z,\ \ip{S\circ M}{Z}):Z\in K_0\}\quad\text{and}\quad\mathcal Y=\{(T,c):T\ge0,\ c\ge v\}
\]
in $\R^{p\times q}\times\R$ are disjoint; $\mathcal X$ is compact and convex, being a linear image of $K_0$, and $\mathcal Y$ is closed and convex. By the strict separation theorem for a compact convex set and a disjoint closed convex set, there are a matrix $\Gamma'$ and real numbers $\beta,\alpha$ with
\[
\ip{\Gamma'}{S\circ Z}+\beta\ip{S\circ M}{Z}\ <\ \alpha\ \le\ \ip{\Gamma'}{T}+\beta c\qquad\text{for all }Z\in K_0,\ T\ge0,\ c\ge v.
\]
The right side is bounded below over $\mathcal Y$, so $\Gamma'\ge0$ and $\beta\ge0$. Taking $T=0$ and $c=v$ gives $\alpha\le\beta v$, and taking $Z=0$ gives $0<\alpha$; hence $\beta>0$. Put $\Gamma=\Gamma'/\beta\ge0$ and $A_0=S\circ M+S\circ\Gamma$. Then $S\circ A_0=M+\Gamma\ge M$, and for every $Z\in K_0$, using $\ip{S\circ\Gamma}{Z}=\ip{\Gamma}{S\circ Z}$,
\[
\ip{A_0}Z=\ip{S\circ M}{Z}+\ip{\Gamma}{S\circ Z}<\alpha/\beta\le v.
\]
On the other hand, take a singular value decomposition $PA_0=\sum_i\varsigma_i\,g_ih_i^{\top}$ with $\varsigma_i>0$ and orthonormal families $(g_i)$ and $(h_i)$, and put $Z=\sum_ig_ih_i^{\top}$. Each $g_i$ lies in the column space of $PA_0$, hence in $U^\perp$, so $QZ=0$; also $\norm Z\le1$. Thus $Z\in K_0$, and $\ip{A_0}Z=\ip{A_0}{PZ}=\ip{PA_0}{Z}=\sum_i\varsigma_i=\tn{PA_0}\ge v$, a contradiction. So some $Z\in K_0$ has $S\circ Z\ge0$ and $\ip{S\circ M}{Z}\ge v$; by the first part its value is exactly $v$ and it attains the maximum.

\emph{The last statement.} Take $M=J$; then $S\circ M=S$ and $v\ge(pq/\sigma)F(r^2\sigma^2/(pq))$ by Theorem~\ref{thm:proj}.
\end{proof}

\section*{Status}

This is version 2 (December 2026) of this note; version 1 is the record hexagon:2612.07654v1 on the Hexagon preprint server (hexagonmath.org). Changes from version 1: Section~\ref{sec:lin} (Theorem~\ref{thm:lin} and Corollaries~\ref{cor:lin} and~\ref{cor:linhad}) is new. Corollary~6.4(c) of version 1, a bound for low-rank matrices with entries bounded above and below, is removed. Its bound is never more than the largest of $0$, the bound of Lokam \cite{Lok01}, and, for $d\le\sqrt n$, the bound of Forster and Simon \cite[Corollary~10]{FS06}; this is proved in the paragraph 'Entries bounded above and below' after the proof of Theorem~\ref{thm:rigid}. Credit to \cite{CLMMPS15} for Lemma~\ref{lem:flat}, and to \cite{SS05}, \cite{Lok01}, \cite{Ras16} and \cite{FSSS03}, is added, the citations of \cite{For02} and \cite{FKLMSS01} give theorem numbers at the source, and several sentences of the exposition are made more precise. No other statement of version 1 changed. No machine-checked formal proof accompanies this version. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Task & AI used\\
\hline
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the project and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models working through Claude Code. Claude Opus 5.5 proved the theorems, first the Hadamard case of Theorem~\ref{thm:proj} with weaker constants and last Theorem~\ref{thm:lin}, new in version 2; Claude Fable 5.2 wrote version 1 and Claude Opus 5.5 revised it. Separate Claude Opus 5.5 runs re-derived the proofs and tested the inequalities numerically on small matrices. An OpenAI model, run through the Codex command-line tool, checked the statements and proofs; the items it raised that were confirmed were repaired, in part by Claude Sonnet 5.5. These checks are not peer review.

\end{document}